\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[unicode,hidelinks,breaklinks]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\U}{\mathcal U}
\title{Frobenius lifts exceptional Chow classes and plane cones have
unbounded divisor torsion}
\author{\small GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}
\date{11 December 2026}
\hypersetup{pdftitle={Frobenius lifts exceptional Chow classes and plane cones have unbounded divisor torsion},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}}
\begin{document}
\maketitle
\begin{abstract}
Let \(Z\) be a proper modification of a henselian local scheme,
an isomorphism off its closed point. In characteristic \(p>0\),
restriction from \(K_0(Z)\) to the reduced exceptional fibre
has a reverse homomorphism whose two composites are powers of
Frobenius pullback. This follows by combining blowup descent of
Kerz, Strunk and Tamme with Drinfeld's vanishing of henselian
\(K_{-1}\). For a smooth exceptional Cartier divisor of dimension
\(d\) on a regular algebraizable model, Chow specialization in
codimensions \(1\) through \(d\) is an isomorphism after inverting \(p(d-1)!\).
We give explicit integral bounds for both kernel and cokernel.
Using Danilov's principal-unit filtration, we show that for
general plane curves of degree \(D\ge4\) the nonradial divisor
group on the strictly local cone has exponent
\(p^{1+\lfloor\log_p(D-3)\rfloor}\) and is detected at exactly
thickness \(D-2\). For every smooth ordinary plane curve we compute
all the images of multiplication by powers of \(p\) and their least
detecting thicknesses. This nonradial group embeds in the quotient by
ordinary algebraic equivalence in every fixed local dimension at least two.
Gordon gave the unipotent description for cones over curves, and
Koll\'ar described the principal-unit sequence and the cones in
characteristic zero.
\end{abstract}

\section{Specialization in both directions}
Let \(R\) be a noetherian henselian local ring of finite dimension,
\(Z\to\Spec R\) proper and an isomorphism outside the closed point.
Write \(E\) for the reduced closed fibre and \(T_b\) for the fibre
cut out by \(\mathfrak m^b\OO_Z\). Use nonconnective algebraic
\(K\)-theory of perfect complexes, and write \(\rho\) for
\(K_0(Z)\to K_0(E)\). If \(B\) has characteristic \(p\),
\(F_B\) denotes its absolute Frobenius.

\begin{theorem}\label{frobenius}
In positive residue characteristic \(p\), both the kernel and
the cokernel of \(\rho\) are killed by a fixed power of \(p\),
including in mixed characteristic. If \(pR=0\), there exist an
integer \(e\ge0\) and a unital ring map \(\sigma:K_0(E)\to K_0(Z)\)
with
\[
     \rho\sigma=F_E^{e*},\qquad \sigma\rho=F_Z^{e*}.
\]
It commutes with the natural exterior power operations.
\end{theorem}

For the Chow statement suppose \(R\) is the strict henselization of
a finite-type germ at a closed point over an algebraically closed
field \(k\) of characteristic \(p>0\). Suppose \(Z\) is regular and
projective over \(R\) and \(i:E\hookrightarrow Z\) is a smooth
Cartier divisor of pure dimension \(d\). Put \(U=Z-E\),
\(L=\OO_E(-E)\). Use the codimension grading on cycles of the
puncture inherited from \(Z\). No retraction onto \(E\) is needed.
\begin{theorem}\label{chow}
With \(q=p^e\) from Theorem~\ref{frobenius}, put
\(a_j=q^j(j-1)!\). For every \(1\le r\le d\), the maps
\[
 \CH^r(Z)\xrightarrow{i^!}\CH^r(E),\qquad
 \CH^r(U)\longrightarrow \CH^r(E)/c_1(L)\CH^{r-1}(E)
\]
have cokernel killed by \(a_r\) and kernel killed by
\(q^r\prod_{j=r}^d(j-1)!\). Hence both are isomorphisms after
inverting \(p(d-1)!\). For divisors \(q\) kills each kernel and
cokernel. For \(r=d\) the two maps are surjective integrally.
\end{theorem}
The second specialization takes the refined intersection of any
Chow lift to \(Z\). For example, on a three-dimensional model
with smooth exceptional surface the two Chow specializations are
isomorphisms away from the single prime \(p\). The construction
realizes individual classes. A family over a projective variety
has a different base, on which a negative \(K\)-group can obstruct
the lifting of the family.

The blowup-descent theorem of Kerz, Strunk and Tamme gives a
pro-exact sequence in all characteristics \cite[Th.~A and (1.6),
arXiv pp.~2--3]{KST}. Drinfeld kills its negative endpoint for
the local henselian base \cite[Th.~3.7 and Rem.~(ii), arXiv
p.~8]{Drinfeld}. The homomorphism in Theorem~\ref{frobenius} uses
both parts of this exactness: detection at a finite level and
stabilization of images at a deeper level. Geisser and Hesselholt
give the finite-level bounds in mixed characteristic
\cite[Th.~A, p.~29]{GH}. The transfer to integral Chow groups
uses the leading term of Riemann--Roch without denominators.

\section{A finite level that lifts classes}
\begin{lemma}\label{level}
Restriction is an isomorphism from the constant \(K_0(Z)\) to
\(\{K_0(T_b)\}_b\) as pro-abelian groups. There exist \(m\ge n\)
with \(\operatorname{res}_n:K_0(Z)\to K_0(T_n)\) injective
and
\[
    \operatorname{im}\bigl(K_0(T_m)\to K_0(T_n)\bigr)
       =\operatorname{im}(\operatorname{res}_n).
\]
In particular there is a unital ring homomorphism
\(g:K_0(T_m)\to K_0(Z)\) with \(g\operatorname{res}_m=1\);
its restriction to \(E\) is restriction from \(T_m\).
\end{lemma}
\begin{proof}
The segment of the blowup sequence at \(K_0\) is
\[
 \Z\longrightarrow K_0(Z)\oplus\Z
     \longrightarrow\{K_0(T_b)\}_b\longrightarrow K_{-1}(R).
\]
Both local bases have rank group \(\Z\) and the first map
is \(u\mapsto(u[\OO_Z],u)\). Its quotient is canonically
\(K_0(Z)\). Drinfeld's vanishing of the last group shows that
restriction is a pro-isomorphism. The kernels form a pro-zero
system of subgroups of a fixed group, with inclusions as
transition maps, so one is zero. For that level \(n\), the
pro-zero cokernel system supplies \(m\) with the displayed
property. Define \(g\) by restriction to \(T_n\) followed by
the inverse of \(\operatorname{res}_n\) on its image. This is
a ring homomorphism and commutes with all natural exterior power
operations, by injectivity at \(n\).
\end{proof}
The same pro-sequence is used for characteristic-zero cone
resolutions in \emph{Kodaira--Spencer cokernels compute nonradial
curve classes on strictly local cones in characteristic zero}.
Here the deeper image supplies the reverse map even on a model
without a projection onto its fibre. The injective half, which
holds without henselianity, also enters \emph{One-cycle groups of
local threefolds with finite residue field are finite, with unbounded
ranks in unramified towers}.

\begin{proof}[Proof of Theorem~\ref{frobenius}]
In characteristic \(p\), take \(e\) such that the \(p^e\)-th
power of each element of the nilpotent ideal defining \(E\) in
\(T_m\) is zero. The \(e\)-fold Frobenius of \(T_m\) factors
as \(T_m\xrightarrow{h}E\hookrightarrow T_m\). Set \(\sigma=gh^*\).
Restriction to \(E\) gives \(\rho\sigma=F_E^{e*}\).
For \(v\in K_0(Z)\) one has \(h^*\rho(v)=
F_{T_m}^{e*}(v|_{T_m})\). Using \(g\operatorname{res}_m=1\)
gives the other identity.

For positive residue characteristic use \(T_n\) for the kernel
and \(T_m\) for the cokernel. A power of \(p\) vanishes on each of
these schemes, and the ideal of \(E\) is nilpotent. On every affine
open and affine intersection, Geisser and Hesselholt's Theorem~A
\cite[Th.~A, p.~29]{GH}
bounds the \(p\)-exponent of each relative \(K\)-group in each
degree. A finite affine cover of the separated scheme and
Mayer--Vietoris \cite[Th.~8.1, p.~367]{TT} give such a bound on each
of \(K_0(T_n,E)\) and \(K_{-1}(T_m,E)\): iterating the
Mayer--Vietoris fibre sequence involves only finitely many
groups and extensions in a fixed degree. The first relative group
bounds the kernel by injectivity at \(n\). The exact sequence
at the second group bounds the cokernel of restriction from
\(T_m\); that restriction factors through \(\rho\) by
Lemma~\ref{level}. Taking the larger bound proves the assertion.
\end{proof}

\section{From perfect classes to cycles}
On a regular scheme \(B\) write \(F^jK_0(B)\) for the filtration
by codimension of support under \(K_0(B)=G_0(B)\). There is an
integral surjection \(\CH^j(B)\to F^j/F^{j+1}\) taking a
subvariety to its structure sheaf \cite[\S15.1]{Fulton}.
If \(v\) is a sum of structure-sheaf classes representing a
codimension-\(j\) cycle \(z\), then
\[
 c_\ell(v)=0\ (1\le\ell<j),\qquad
 c_j(v)=(-1)^{j-1}(j-1)!\,z
\]
by Riemann--Roch without denominators
\cite[Ex.~15.3.6, p.~298]{Fulton}. Classes supported in greater
codimension have zero \(j\)-th Chern class. These formulas apply
to the local model by descent: the projective morphism, the
finitely many coherent sheaves and their supports descend to
a pointed \'etale neighbourhood. Regularity descends near the
closed fibre, hence smoothness over the perfect ground field;
properness permits shrinking on the base. Cycles, their
multiplicities and finite relations pass to the limit.

\begin{proof}[Proof of Theorem~\ref{chow}]
For a target cycle \(z\) in codimension \(r\), choose the
structure-sheaf sum \(v\) on \(E\). By naturality and the
splitting principle,
\[
      i^!c_r(\sigma v)=c_r(F_E^{e*}v)=q^r c_r(v).
\]
This gives the cokernel bound on \(Z\).

The map \(\rho\) preserves the support filtration and on its
graded group agrees with refined Cartier intersection under the
cycle-class surjection. A subvariety meeting \(E\) properly gives
its intersection lengths by its two-term Cartier resolution. For
a subvariety \(W\) contained in \(E\) the derived restriction
is \((1-[L])[\OO_W]\) on \(E\). It has leading cycle
\(-c_1(L)[W]\), as one sees by expressing \(L\) as a quotient
of two sufficiently ample line bundles with effective divisors
meeting \(W\) properly. Their exact sequences compute the
required difference in the associated graded group. This
also proves the assertion one step deeper in the filtration.

Now take \(z\) in the kernel of \(i^!\) and form \(u\in F^rK_0(Z)\)
from a representative. We have \(\rho u\in F^{r+1}K_0(E)\).
Write \(\Gamma^j\) for the gamma filtration on \(K_0\),
generated by products of \(K\)-theoretic Chern classes of total
degree at least \(j\). On a smooth variety \(\Gamma^j\subset F^j\).
The cycle class from Chow to \(\mathrm{gr}_F K_0\) carries the
ordinary Chern class \(c_j(v)\) to the leading part of its
\(K\)-theoretic Chern class \(c_j^K(v)\)
\cite[Prop.~3.2, author pp.~4--5]{KM}.
These formulas pass to \(Z\) by the same \'etale descent as above.

For \(v\in F^j K_0(E)\), Jouanolou's Riemann--Roch without denominators
\cite{Jouanolou}, \cite[\S15.3]{Fulton} gives
\[
  (j-1)!\,v-(-1)^{j-1}c_j^K(v)\in F^{j+1}K_0(E).
\]
Indeed the cycle representing \(v\) has Chern class equal to its
signed factorial multiple in degree \(j\). For \(j=r+1,\ldots,d\)
successively subtract these \(K\)-theoretic Chern classes, all in
\(\Gamma^{r+1}\). Since \(F^{d+1}K_0(E)=0\), this gives
\[
   P F^{r+1}K_0(E)\subset\Gamma^{r+1}K_0(E),
             \qquad P=\prod_{j=r+1}^d(j-1)! .
\]
The lambda homomorphism \(\sigma\) preserves the gamma filtration;
it preserves rank-zero classes on each component, since
\(\rho\sigma=F_E^{e*}\) and each component of the regular \(Z\)
meets the closed fibre by properness. Thus
\(\sigma(P\rho u)=P F_Z^{e*}u\) belongs to \(F^{r+1}K_0(Z)\).
Its \(r\)-th Chern class is zero. On the other hand this class is
\(Pq^r(-1)^{r-1}(r-1)!z\), by the vanishing of the lower Chern
classes and the splitting principle for Frobenius. This proves
the kernel bound. For \(r=1\) a line bundle trivial on \(E\) has \(q\)-th power
trivial by applying \(\sigma\rho=F_Z^{e*}\) to its class and
taking the determinant. Taking determinants in
\(\rho\sigma=F_E^{e*}\) proves the corresponding cokernel bound.

Chow localization and \(i^!i_*=-c_1(L)\) pass the bounds to
\(U\). In particular a lift of a kernel element can first be
corrected by an exceptional cycle before applying the bound on
\(Z\). Finally, to lift any closed point \(x\) on \(E\), take
\(d\) sufficiently ample sections on \(Z\) whose restrictions to
\(E\) have finite common zero set and independent derivatives
at \(x\). Restriction surjectivity in high degree and Bertini with
a first jet give such sections over the infinite field \(k\).
Their cut is proper and quasi-finite over the local base:
the proper image of the non-quasi-finite locus misses the closed
point. Henselianity separates the finite factor at \(x\). The
\(d\) local equations and the equation of \(E\) form a system of
parameters with independent cotangent classes in the regular
local ring of \(Z\). This factor is a regular curve meeting the
fibre once at \(x\). Thus the top specialization is onto.
The same transverse cut and henselian factor occur in
\emph{Quartics with one completed cusp realize every divisor class
rank from zero to nine}.
\end{proof}

\section{The nonradial group of a plane cone}
Fix a smooth plane curve \(C\) of degree \(D\ge4\) over an
algebraically closed field \(k\) of characteristic \(p\).
For \(m\ge0\) put \(V=\PP^m\times C\),
\(L=\OO_{\PP^m}(1)\boxtimes\OO_C(1)\), and let \(U\) be the
puncture of the strict henselization or completion of the full
affine cone of \((V,L)\) at the vertex. Write \(Z\) for the
blowup and \(M=D-3\). A class is radial if it is pulled back
from \(V\). For line bundles, ordinary algebraic equivalence
is generated by differences between two fibres on the product
with a smooth connected projective parameter curve.
\begin{theorem}\label{plane}
Let \(B\) be the kernel of \(\Pic(Z)\to\Pic(V)\).
It has a finite filtration with successive additive \(k\)-vector
groups of dimensions
\[
              \binom{m+j}{m}\binom{M-j+2}{2},
                  \qquad 1\le j\le M .
\]
The least \(n\) for which \(\Pic(Z)\to\Pic(nV)\) is injective is
\(D-2\). For \(m=0\) this is also the least detecting thickness
of \(K_0(Z)\). On the puncture \(B\) is a direct summand. The full quotient by
ordinary algebraic equivalence is
\[
     \Pic(U)/{\sim_{\mathrm{alg}}}\ \simeq\
     \begin{cases}
        B\oplus\Z/D,&m=0,\\
        B\oplus\Z,&m>0 .
     \end{cases}
\]
If \(q\) is the greatest power of \(p\) at most \(D-3\), then
\(pq\) kills \(B\). For curves in a nonempty Zariski-open subset
of the smooth plane curves of degree \(D\), the exponent of \(B\)
is exactly \(pq\). Thus no exponent depending only on the local
dimension bounds these specialization kernels, even over
\(\overline{\mathbb F}_p\).
\end{theorem}
\begin{proof}
The hypersurface sequence of \(C\subset\PP^2\) identifies its full
section ring in nonnegative degrees with the homogeneous coordinate
ring. The section ring of \(V\) is the Segre product and is
generated in degree one. It is normal as the full section ring
of a normal polarized variety. The global blowup is the total
line bundle \(\operatorname{Tot}(L^{-1})\); this follows in
degree-one charts by dividing homogeneous coordinates by their
nonzero generator. After the flat base changes it is still regular
(ind-\'etaleness or excellence), with a projection \(Z\to V\).
The \(n\)-th neighbourhood \(V_n=nV\) has ring
\(\bigoplus_{j=0}^{n-1} L^j\) with truncated multiplication.
Both local bases have these same neighbourhoods.

The constant \(K_0(Z)\) is the inverse limit of \(K_0(V_n)\)
by Lemma~\ref{level}. A compatible collection of line classes
gives compatible \(K_0\)-classes; the determinant of their unique
antecedent realizes the line on \(Z\). If a line restricts trivially
at every level, its class equals the unit at all levels, and taking
the determinant proves triviality on \(Z\). Thus \(\Pic(Z)\) is
the inverse limit of the finite-neighbourhood Picard groups.
For complete cones Danilov proved the decomposition into the radial
group and the stabilized group of principal units, including its
successive \(H^1(V,L^j)\) layers when the obstruction groups vanish
\cite[\S3, Theorem and Corollary; \S4, Prop.~6, pp.~496--497]{Danilov}.
His Proposition~8 and the following remark (p.~498) split the
layers by logarithms over a \(\mathbb Q\)-algebra and, in
characteristic \(p\), below weight \(p\). Here the local \(K\)-theory comparison also
realizes the layers on the strict henselization. Elkik proves
the comparison of punctured henselian and complete Picard groups
at an isolated singularity \cite[Cor.~1 after Th.~3 and the
following lemma, p.~573]{Elkik}. For surface cones Gordon found
\(p\)-torsion in the kernel from the local Brauer group to the
Brauer group of the fraction field \cite{Gordon}. Bright attributes
the unipotent description for a cone over a smooth projective
curve to Gordon \cite[Rem.~6.2]{Bright}.
Koll\'ar describes the principal-unit sequence for thickened
exceptional divisors and the resulting stabilization over a complete
local base \cite[Ex.~4.1, (4.1.2)--(4.1.4), p.~469]{Kollar}.
His cone calculation in characteristic zero identifies the positive
graded summands \cite[Ex.~4.2, (4.2.3), pp.~469--470]{Kollar}.
In characteristic \(p\) multiplication can connect them; the
resulting exponent is computed below.
The truncation splits off its radial \(\Pic(V)\). Its kernel
at level \(n\) is \(H^1(V,\U_n)\) for the multiplicative sheaf
\[
            \U_n=1+\bigoplus_{j=1}^{n-1}L^j .
\]
The kernel from \(\U_{j+1}\) to \(\U_j\) is \(L^j\) additively.
Global units lift at each step by retaining all coefficients.
Moreover \(H^2(V,L^j)=0\) for \(j>0\), by K\"unneth and the
cohomology of projective space. The successive Picard kernels
are therefore \(H^1(V,L^j)=H^0(\PP^m,\OO(j))\otimes
H^1(C,\OO_C(j))\). Adjunction gives \(K_C=\OO_C(M)\) and
Serre duality yields the displayed dimensions. They vanish
for \(j>M\) and the \(j=M\) layer is nonzero. This gives
\(B=H^1(V,\U_{M+1})\) and its least detecting thickness.
When \(m=0\), the Zariski descent spectral sequence on the
one-dimensional \(V_n\) gives rank and determinant
\(K_0(V_n)=\Z\oplus\Pic(V_n)\): the two terms in total degree
zero are the sections of the rank sheaf and \(H^1(\OO^\times)\),
and determinant induces the identity on the latter by gluing
trivializations. The rank summand splits. Hence the same level is
necessary and sufficient for \(K_0(Z)\).

The exceptional divisor class is the radial \(L^{-1}\), so
\(\Pic(U)=(\Pic(V)/\Z L)\oplus B\). Each generator of ordinary
algebraic equivalence comes from a homomorphism out of the
degree-zero Jacobian of its proper parameter curve on \(k\)-points,
by intersection and proper projection from the parameter. These
groups are divisible even at \(p\), while \(B\) is bounded:
raising a truncated principal unit to the \(pq\)-th power kills
it because \(pq>M\). Thus ordinary equivalence has zero projection
to \(B\). The only possible remainder is in the image of
\(\Pic^0(C)\): extend a family by divisor closure to \(Z\) times
its curve and restrict to \(V\) times the same curve. Its two fibres
have the same numerical degree on \(C\) and the same projective
space degree. Conversely all of \(\Pic^0(C)(k)\) is realized by
the radial diagonal family and sums of point differences. The
degree of \(\OO_C(1)\) is \(D\); for \(m>0\) the two integer
degrees are quotiented by the primitive vector \((1,D)\).
This proves the formula for the ordinary quotient.

It remains to attain the exponent. The plane hypersurface sequence
identifies \(H^1(C,\OO_C(1))\) with
\(H^2(\PP^2,\OO(1-D))\). Take the \v Cech monomial
\(\beta=1/(X^M YZ)\). In the corresponding description at
weight \(q\), Frobenius sends \(\beta\) to \(F^{q-1}\beta^q\):
multiplication by \(F^{q-1}\) compares the left terms of the two
hypersurface sequences. This is the twisted form of Katz's
hypersurface Frobenius calculation \cite[(2.3.7.16), p.~36]{Katz}.
For \(F=F_0+\lambda X^{M+1}YZ\) with \(F_0\) smooth,
the coefficient of \(\lambda^{q-1}\) in that image is
\[
                         \frac{1}{X^{M-q+1}YZ}.
\]
All three exponents are positive, so this is a nonzero class of
\(H^2(\PP^2,\OO(q-D))\). Smoothness and nonvanishing are nonempty
opens in the full parameter space; their intersection has points
over every algebraically closed \(k\). For \(m>0\) tensor \(\beta\)
with a nonzero coordinate on \(\PP^m\) and take its \(q\)-th power.
Lift this weight-one class to \(B\). Its \(q\)-th multiple has
first possibly nonzero term in weight \(q\), where it is exactly
the nonzero Frobenius image just computed. This is an actual
nonzero class since global units lift at every preceding level.
Thus it has order \(pq\).
\end{proof}

\begin{theorem}\label{ordinaryprofile}
For every smooth ordinary plane curve in Theorem~\ref{plane} and
every \(q=p^a\), put \(J=\lfloor M/q\rfloor\). The image \(qB\)
has, on geometric points, a filtration by additive \(k\)-vector groups in weights
\(qj\) of dimensions
\[
           \binom{m+j}{m}\binom{M-qj+2}{2},\qquad 1\le j\le J.
\]
If \(J>0\), its least detecting thickness is \(qJ+1\); if \(J=0\),
it vanishes. In particular every ordinary plane curve attains the
exponent of Theorem~\ref{plane}.
\end{theorem}
\begin{proof}
Project \(V\) onto \(C\). In the truncated units \(1+\sum_{j=1}^M L^j\)
the graded direct images are
\(S_j\otimes\OO_C(j)\), where \(S=k[x_0,\ldots,x_m]\).
The higher direct images vanish: for each positive weight
this is the cohomology of \(\OO_{\PP^m}(j)\), and descending
induction on the weight filtration gives the assertion for the
units. The direct images have truncated polynomial multiplication
on any trivialization of \(\OO_C(1)\). Thus \(B\) is the
first cohomology on \(C\) of these polynomial units, denoted
by \(\mathcal A\).

Taking the \(q\)-th power of a unit replaces each coefficient
by its \(q\)-th power and each monomial \(x^\alpha\) by
\(x^{q\alpha}\). Denote by \(\mathcal V_q\) the subgroup
of \(\mathcal A\) supported on multiindices divisible by \(q\)
in every coordinate. Multivariable principal-unit coordinates
and their decomposition along primitive exponent rays are classical; see
\cite[Lem.~2.3 and its proof]{Wickelgren} and \cite[\S2]{AGHL}. Here they act on the cohomology of twisted
line bundles on \(C\). The only positive weights of \(\mathcal V_q\) are \(qj\)
for \(1\le j\le J\); its additive layer there is a direct
sum of \(\binom{m+j}{m}\) copies of \(\OO_C(qj)\).
The inclusion induces an injection on \(H^1\). Indeed divide
each truncated unit by its subseries in the divisible
multiindices (including its constant term one). Multiplication
by a unit in \(\mathcal V_q\) multiplies that subseries by
the same unit. Division therefore gives a unique representative
of the coset with zero coefficients at those positive multiindices.
This operation respects changes of frame, so global sections of
the quotient have global representatives. The same proof works
at each truncation.

It remains to show that \(H^1(\mathcal A)\to H^1(\mathcal V_q)\)
induced by the power is onto. On the weight-\(j\) layer it sends
the coefficient of \(x^\alpha\) to its Frobenius image at
\(x^{q\alpha}\). To see that
\[
 F^{a*}:H^1(C,\OO_C(j))\longrightarrow H^1(C,\OO_C(qj))
\]
is onto, choose a nonzero \(s\in H^0(C,\OO_C(1))\).
Multiplication by \(s^{qj}\) maps \(H^1(C,\OO_C)\) onto
\(H^1(C,\OO_C(qj))\), since the quotient sheaf has finite
support. This map, composed with \(F^{a*}\) on \(H^1(C,\OO_C)\),
factors through multiplication by \(s^j\) followed by the
displayed Frobenius. The first Frobenius is bijective by
ordinarity. Surjectivity on \(H^1\) of the truncated unit groups
now follows by induction from the short exact sequences of successive
weights, since \(H^2\) of each additive layer on a curve is zero.
In these sequences the layers inject on \(H^1\): a global truncated
unit lifts by retaining its coefficients. Serre duality gives
\(h^1(\OO_C(qj))=\binom{M-qj+2}{2}\).
The top layer when \(J>0\) is nonzero, vanishes on \(qJV\),
and survives on \((qJ+1)V\) by the same injection at that
truncation. There are no further layers.
\end{proof}
Miller's hypersurface theorem gives ordinarity for a general plane
curve in every degree and characteristic \cite[introduction, p.~96]{Miller}.
Koblitz attributes the hypersurface result to Miller and gives
a curve proof \cite[\S6, p.~142; Th.~5, p.~145 and remark on p.~147]{Koblitz};
see also Illusie's theorem for general complete intersections
\cite[Th.~0.1, p.~375]{IllusieOrd}. For a general curve the
exponent follows as well from Danilov's principal units and the
surjectivity on \(H^1\) just used. The direct calculation in
Theorem~\ref{plane} identifies one attaining class without
testing ordinarity.
The untwisted leading-coefficient calculation for a pencil in
\emph{Correspondences split plane Jacobians from the cokernel of
ordinary restriction on punctured local schemes} uses the same
Frobenius formula. Here its positive twist detects a line class.

\paragraph{The exponent-two locus for quintics.}
For a smooth quintic in characteristic two, the exponent is two
exactly when the coefficients of \(X^3YZ,XY^3Z,XYZ^3\) in its
equation \(F\) are all zero. In the complementary open the exponent
is four and \(2B\) is an additive vector group of dimension \(m+1\)
on geometric points. Indeed the three weight-one basis monomials on
the curve have denominator exponents that permute \((2,1,1)\).
The sole weight-two target on the curve has denominator \(XYZ\).
For \(1/(X^2YZ)\), precisely the \(X^3YZ\) term of \(F\)
survives in its twisted square; the other two columns are the
permutations. The group has no higher weight. Thus over the
algebraically closed field the image at weight two is either zero
or the whole curve line, tensored with the \(m+1\) independent
squares of projective coordinates. The weight-one layer of \(B\)
is always nonzero. The three independent linear equations cut a
codimension-three subspace of the coefficient space, meeting the
smooth locus at the Fermat quintic. Their common vanishing is
intrinsic by the description as a Frobenius map.

\begin{figure}[ht]
\centering
\(\displaystyle
 \underbrace{\beta}_{1}
 \xrightarrow{\ \times2\ }
 \underbrace{2\beta}_{2}
 \xrightarrow{\ \times2\ }
 \underbrace{4\beta}_{4}
 \xrightarrow{\ \times2\ }
 \underbrace{8\beta}_{8}
 \xrightarrow{\ \times2\ }0
\)
\caption{A general plane curve of degree eleven in characteristic two.
Here \(\beta\) is a lift of the weight-one class in the proof of
Theorem~\ref{plane}. Each subscript is the first nonzero weight of
the indicated line class. The last class is visible on \(9V\)
and restricts to zero on \(8V\).}
\end{figure}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, proved finite detection,
reduced-fibre injectivity on \(K_0[1/p]\) without henselianity in
characteristic \(p\), and the retracted smooth-cone isomorphism
in \emph{Grothendieck's local Lefschetz
conjectures for algebraic cycles}, 30 November 2026. Claude Opus
5.5 (Anthropic) at effort max read that manuscript on 1 December
and checked Koll\'ar's cone example. In the later manuscript
\emph{Residue fields, ordinary restriction and exceptional fibres
in the local Lefschetz problem}, 3 December 2026, GPT-6 Astra
(OpenAI), ChatGPT Pro mode, bounded the specialization kernels in
every codimension by an Adams polynomial. It obtained the factor
\(p^{er}\) from Frobenius on a detecting thickening, with additional
factors \(p^j-p^r\) for \(r<j\le d\). It lifted top cycles by
henselian transverse slicing and computed the additive
degree-four plane-curve example. GPT-6.2 Astra (OpenAI), in
Codex, at reasoning effort max, obtained the two Frobenius
composites and the two-sided integral Chow bounds, applied
Danilov's filtration to compute the detecting thickness, and
obtained the sharp plane-cone exponent and the filtration of
all multiple subgroups for an ordinary plane curve. GPT-6.2 Astra
(OpenAI), in Codex, at reasoning effort ultra, verified the
proofs, classified the exponent-two quintics in characteristic two,
and supplied the gamma-filtration improvement to the kernel bound
and the Frobenius surjectivity argument for ordinary plane curves.
Gemini~4 Neon (Google) at extra high effort proofread the staging build and normalized the bibliography.
No human has checked this paper.
To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\small\raggedright

\endgroup
\end{document}